\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage{balance}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Exact dissipation floors from partially measured phase fluctuations},pdfauthor={Mark Gladden},pdfsubject={CXS61-06d, consolidated research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\KL}{KL}
\newcommand{\E}{\mathbb E}

\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\trans}{\mathrm T}
\newcommand{\ip}[2]{\langle #1,#2\rangle_\pi}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\title{Exact dissipation floors from partially measured phase fluctuations}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{8 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Stationary phase signals can have independent one-time values and vanishing cross-correlations and cross-responses while sharing thermodynamic cost. We determine the least entropy production compatible with calibrated unit-modulus readouts, prescribed damped-rotation correlations, physical potential responses, and selected short-time joint phase fluctuations. A standard vector-current bound becomes an exact semidefinite completion formula. Positive-definite completions have torus realizations; finite chains match the same wrapped data exactly and approach the same cost. Positive-definite affine feasibility is necessary and sufficient for finite-chain realization, and nonzero drift prevents finite-chain attainment. The measurement-graph specialization gives the known Lov\'asz theta number of the complement. We then separate this exact inverse problem from statistical inference. Valid external generator-norm caps yield conservative derivative intervals from independent stationary endpoint experiments with bounded, conditionally independent instrument errors. For noiseless smooth diffusions, a fourth-moment estimate gives sufficient root-$n$ widths for damping and phase-cofluctuation derivatives at shrinking predeclared lags. Uniform correlation/response accuracy alone does not supply the required caps. An established finite-lag endpoint inequality provides a cap-free dissipation alternative. Scoped Lean results verify finite weighted algebra and conditional certificate components, not the complete stochastic or thermodynamic theorems.
\end{abstract}\vspace{0.8em}]

\section{Introduction}\label{sec:intro}
Suppose five bounded phase signals each display the same damped oscillation. Their ordinary cross-correlations vanish, their linear cross-responses vanish, and their one-time values are independent. These facts do not decide whether their increments share a thermodynamic drive. Information about joint increments appears in two-time statistics involving four readout factors.

For example, on the two-torus let
\begin{equation}\label{eq:sharing}
 d\theta=\one\,dt+\sqrt{2D_r}\,dW,\qquad
 D_r=\begin{pmatrix}1&r\\r&1\end{pmatrix},\quad |r|<1,
\end{equation}
and observe $z_a=e^{i\theta_a}$. The stationary law is uniform product measure. Every $r$ gives identical single-mode correlations and energy-conjugate responses, with zero ordinary cross blocks at every lag. Yet the entropy-production rate is $2/(1+r)$, equal to $2$ at $r=0$ and $4/3$ at $r=1/2$. The latter model remains strictly elliptic (Fig.~\ref{fig:sharing}).

The underlying current inequalities and cost-sharing mechanism are established. Multidimensional thermodynamic uncertainty relations use current means and their correlations~\cite{dechant}; correlation-function bounds include phase-area statistics and driven-ring saturation~\cite{raux}; correlated-mobility phase models already exhibit thermodynamic sharing~\cite{chatzittofi}. Positive-semidefinite constraints also appear in broader counting-variable inference~\cite{buschmann}. Our main question is an exact inverse problem: does the current lower bound remain sharp after the complete prescribed wrapped correlation and physical response functions are imposed?

We prove that it does, and identify the finite-chain feasibility boundary. The finite construction combines familiar positive directional stencils and entropy-consistent discretization ideas~\cite{fehrenbach,ngo,nartallo} with exact corrections for the wrapped-character and sine-increment constraints. Full correlation and response then follow from character closure. The resulting graph and inverse-correlation formulas are applications of known matrix identities~\cite{frane,karger,feige,lovasz,grone}, not new graph theorems.

A second question concerns measurement. A short-lag estimate cannot be inserted as an exact derivative without accounting for bias, instrument error and sampling. We give one conservative inference route under supplied generator-norm caps, and compare it with the established finite-lag endpoint bound of Raux, Maier and Seifert~\cite{raux}. Nonasymptotic thermodynamic inference and noisy covariation already have substantial precedents~\cite{bebon,otsubo,zhang}. Related same-project work, C108, already shows why good correlation/response fits need not certify infinitesimal generator residuals~\cite{c108}. Those limits are part of the information required for the present result.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure1_sharing.pdf}
\caption{Exact two-phase family~\eqref{eq:sharing}. The common diagonal correlation component is shown above; its physical response component is identical here. All ordinary cross blocks vanish for every $r$. Below, actual entropy production varies with the unmeasured increment coupling $h_{12}=r$. The marked $r=1/2$ model is strictly elliptic. Curves are analytic, not measured or simulated.}\label{fig:sharing}
\end{figure}

\section{Physical model and exact data}\label{sec:model}
Set $k_BT=1$. The diffusion class $\mathcal D$ consists of smooth stationary overdamped diffusions on compact connected manifolds without boundary, with smooth positive stationary density, positive-definite diffusion tensor $D_X$, and smooth readouts. The class $\mathcal J$ consists of finite irreducible continuous-time Markov chains with bidirectional allowed transitions. All state variables, including hidden ones, have even time-reversal parity. Entropy production $\sigma$ is the full-state stationary path-reversal rate. We impose no common upper rate, state-count, mobility or ellipticity bound across models.

The exact-data problem has deterministic readouts
\begin{equation}\label{eq:support}
 z_a=Y_{a1}+iY_{a2},\qquad |z_a|=1,\qquad \E Y_{a\mu}=0.
\end{equation}
Unit support is a separate calibration, not a conclusion of a covariance fit. Given $\E|z_a|^2=1$, it is equivalent to the saturated cap $\E|z_a|^4\le1$. For $t\ge0$, prescribe
\begin{equation}\label{eq:target}
\begin{aligned}
 K_{ab}(t)&=\E[Y_a(t)Y_b(0)^\trans]
   =\frac{\delta_{ab}}2e^{(-\lambda_a I+b_aJ)t},\\
 R_{ab}(t)&=\delta_{ab}\lambda_a K_{aa}(t),\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad\lambda_a>0.
\end{aligned}
\end{equation}
Write $b=(b_1,\ldots,b_m)^\trans$. The causal impulse response is to a change of potential $-f\cdot Y$, with the mobility held fixed within each model. Jump rates become
\begin{equation}\label{eq:probe}
 k_{ij}(f)=k_{ij}\exp\{f\cdot(Y_j-Y_i)/2\};
\end{equation}
for a diffusion the perturbation adds $D_X\nabla(f\cdot Y)$ to the drift. With backward generator $L$, stationary adjoint $L^*$, and $L_s=(L+L^*)/2$, the physical response is~\cite{baiesi}
\begin{equation}\label{eq:response}
 R_{uv}(t)=-\ip{e^{tL}Y_u}{L_sY_v}.
\end{equation}
Thus a time-dependent field $\varepsilon f(s)$ changes the mean, to first order, by $\varepsilon\sum_v\int_0^t R_{uv}(t-s)f_v(s)\,ds$. The source $-L_sY_v$ is derived in Appendix~\ref{app:response}; it is not a separately fitted input matrix.

For a set $E$ of unordered pairs, additionally prescribe
\begin{equation}\label{eq:h}
 q_a(t)=\operatorname{Im}[z_a(t)\bar z_a(0)],\qquad
 h_{ab}=\lim_{t\downarrow0}\frac{\E[q_a(t)q_b(t)]}{2t}.
\end{equation}
These are fourth-order two-time data, not ordinary cross-covariances. The measurement graph records supplied entries, not physical interactions. Assume that $D_{aa}=\lambda_a$ and $D_{ab}=h_{ab}$ on $E$ admit a real symmetric positive-definite completion. Define
\begin{equation}\label{eq:sdp}
\begin{aligned}
 V(\lambda,b,h)=\min_{D=D^\trans,\,s}\quad&s\\
 \text{subject to}\quad&\begin{pmatrix}D&b\\b^\trans&s\end{pmatrix}\succeq0,\\
 &D_{aa}=\lambda_a,\quad D_{ab}=h_{ab}\ (ab\in E).
\end{aligned}
\end{equation}
The block includes the singular range condition. No inverse is assigned to a singular matrix. Noisy observations enter a separate experiment in Section~\ref{sec:inference}; they do not change the meaning of these exact latent constraints.

\section{Sharp completion and its finite-chain boundary}\label{sec:completion}
\begin{theorem}[Exact wrapped-data completion]\label{thm:completion}
Under the positive-definite completion assumption, the infimum of $\sigma$ subject to~\eqref{eq:support}--\eqref{eq:h} is $V$ in each of $\mathcal D$ and $\mathcal J$. In $\mathcal D$ the infimum is unchanged if the full one-time law is required to be independent uniform phases. In $\mathcal J$ it is unchanged if competitors are restricted to translation-invariant chains on finite product phase grids, with independent uniform discrete marginals; the grid may vary along the sequence.

For $\lambda_a>0$, a finite chain realizes the specified functions and entries if and only if they admit a positive-definite completion $D$. If $b\ne0$, no finite chain attains $V$. If $b=0$, a finite reversible chain attains $V=0$.
\end{theorem}
The proof has three parts, given in Appendices~\ref{app:completion} and~\ref{app:chains}. First, the physical current Gram matrix satisfies
\begin{equation}\label{eq:gram}
 \begin{pmatrix}G&b\\b^\trans&\sigma\end{pmatrix}\succeq0,
 \qquad G_{ab}=h_{ab},\quad G_{aa}\le\lambda_a.
\end{equation}
For diffusions the diagonal is equal to $\lambda_a$. For chains, padding by $\diag(\lambda_a-G_{aa})$ preserves the measured entries and gives a feasible point in~\eqref{eq:sdp}. This is the established vector-current inequality, with the phase normalization made explicit.

Second, every positive-definite completion has the torus realization
\begin{equation}\label{eq:torus}
 d\theta=b\,dt+\sqrt{2D}\,dW,
 \quad z_a=e^{i\theta_a},\quad \sigma=b^\trans D^{-1}b.
\end{equation}
Uniform Fourier orthogonality and the character eigenvalues reproduce every correlation and physical-response block. Mixing an optimal feasible block with a strictly feasible one approaches singular optima through elliptic models, without changing any supplied entry or the product-uniform one-time law.

Third, write $D$ as a finite positive sum of integer-direction matrices $vv^\trans$, with positive coordinate and pair-direction reserves. At mesh $\varepsilon=2\pi/N$, triangular corrections make the cosine damping and sine-product entries exact. Force-aligned forward/backward biases, followed by coordinate drift corrections, give positive rates, exact character eigenvalues and entropy converging to $b^\trans D^{-1}b$. The exact correction, rather than an unqualified continuum approximation, enforces all measured pairs. Rates and state counts may grow.

The finite-chain boundary follows from the strict diagonal slack
\begin{equation}\label{eq:strictslack}
 \lambda_a-G_{aa}
 =\frac12\sum_e T_e(1-\cos\Delta\theta_{e,a})^2>0,
\end{equation}
where $T_e$ is stationary edge traffic. Thus every compatible finite chain supplies a positive-definite completion. Singular-only affine feasibility excludes finite chains even when the block SDP has a finite value. It need not exclude a diffusion: a driven circle with $z_1=e^{i\theta}$ and $z_2=e^{2i\theta}$ realizes $(\lambda,b,h_{12})=((1,4),(1,2),2)$ at cost one, with a singular completion. Its joint one-time phase law is not product uniform.

The theorem concerns an infimum over compatible models, not the actual dissipation of an unidentified one. A positive-definite optimum gives an attaining diffusion; no general diffusion nonattainment claim is made for singular optima. A continuous product-uniform law cannot be imposed on a finite chain.

\section{Measurement graphs and deterministic intervals}\label{sec:graphs}
With no supplied pairs, the known inverse-correlation identity~\cite{frane} gives
\begin{equation}\label{eq:empty}
 V=\max_a b_a^2/\lambda_a.
\end{equation}
For $c=\max_a b_a^2/\lambda_a>0$, the witness is $D_*=bb^\trans/c+\diag(\lambda_a-b_a^2/c)$. A unique maximizing coordinate makes this completion positive definite; ties may require regularization. For example, $\lambda=(1,5,10)$, $b=(1,2,3)^\trans$ and
\[
 D=\begin{pmatrix}1&2&3\\2&5&6\\3&6&10\end{pmatrix}
\]
give cost one, compared with $2.7$ for independent rotors.

For identical modes, $\lambda_a=\lambda$ and $b_a=\beta\ne0$, with measured zeros on a simple graph $G$, the normalized block problem is equivalent to strict vector coloring. Hence~\cite{karger,feige,lovasz}
\begin{equation}\label{eq:graphlaw}
 V=\frac{\beta^2}{\lambda}\vartheta(\overline G).
\end{equation}
The empty graph, a nonempty bipartite graph, the five-cycle, and the complete graph on five vertices give normalized values $1,2,\sqrt5,5$. By Theorem~\ref{thm:completion}, these are both diffusion and finite-chain infima. Ordinary covariance zeros are not measurement edges (Fig.~\ref{fig:graphs}). The chordal application and the exact equivalence are proved in Appendix~\ref{app:graph}.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{figure2_graphs.pdf}
\caption{Five identical phase signals with $\lambda=\beta=1$. Edges specify zeros of $h_{ab}$, not ordinary covariance zeros or interactions. All cases have the same full correlation, physical response and product-uniform diffusion marginal. The plotted diffusion floors are also finite-chain infima, with varying discrete phase grids. The classical five-cycle value exceeds the value from any single measured pair. The covariance-matched Gaussian model has cost $10$ and fails the unit-support calibration.}\label{fig:graphs}
\end{figure*}

For the five-cycle with $\lambda=\beta=1$ and deterministic edge intervals $|h_{ab}|\le\epsilon$, $0\le\epsilon<1$, the exact infimum is
\begin{equation}\label{eq:interval}
 V_\epsilon=\frac5{\sqrt5+(5-\sqrt5)\epsilon}.
\end{equation}
This exceeds the best pair floor $2/(1+\epsilon)$ throughout $\epsilon<1$. A circulant completion proves equality; equivalently, the dual matrix
\begin{equation}\label{eq:dual}
 Q=\sqrt5 I+\frac{5-\sqrt5}{2}A_{C_5}-\one\one^\trans\succeq0
\end{equation}
certifies the lower bound. These deterministic formulas do not themselves provide statistical coverage.

Even a true zero can look nonzero at finite lag. In the torus model, with $\Lambda=\lambda_a+\lambda_b$ and $d=D_{ab}$,
\begin{equation}\label{eq:finitepair}
\begin{aligned}
 \frac{\E[q_aq_b]}{2t}
 ={}&\frac{e^{-(\Lambda-2d)t}\cos[(b_a-b_b)t]}{4t}\\
 &-\frac{e^{-(\Lambda+2d)t}\cos[(b_a+b_b)t]}{4t}\\
 ={}&d+\left(\frac{b_ab_b}{2}-\Lambda d\right)t+O(t^2).
\end{aligned}
\end{equation}
Figure~\ref{fig:intervals} separates deterministic interval uncertainty from this lag bias.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure3_intervals.pdf}
\caption{Analytic consequences. (a) The five-cycle floor exceeds the pair floor for $0\le\epsilon<1$; the open endpoint marks their common limit. (b) For true $h_{12}=0$ and $\lambda_a=b_a=1$, the finite-lag value is $e^{-2t}\sin^2(t)/(2t)$, with tangent $t/2$. Neither panel measures sampling variability or validates confidence coverage.}\label{fig:intervals}
\end{figure}

\section{Finite-repeat inference under supplied caps}\label{sec:inference}
We now drop the exact exponential functions, zero means and orthogonality in~\eqref{eq:target}. Keep the latent physical classes and deterministic unit readouts. Define $H_a(t)=\E[z_a(X_t)\bar z_a(X_0)]$, $\lambda_a=-\operatorname{Re}H'_a(0)$, $b_a=\operatorname{Im}H'_a(0)$, and $h_{ab}$ by~\eqref{eq:h}. Assume externally valid deterministic caps
\begin{equation}\label{eq:cap}
 \norm{Lz_a}_{L^2(\pi)}\le c_a,\qquad c_a\ge0.
\end{equation}
This is a generator norm, not stored thermodynamic energy. It is not estimated from the endpoint samples below.

Put $C_{ab}=c_a+c_b+2\sqrt{c_ac_b}$. Stationary contraction, the unit-support product rule and the carr\'e-du-champ inequality give bias radii
\begin{equation}\label{eq:capbias}
\begin{aligned}
 B_a(t)&=\tfrac23c_a\sqrt{2c_a}\sqrt t,\\
 B_{ab}(t)&=\tfrac13 C_{ab}(\sqrt{2c_a}+\sqrt{2c_b})\sqrt t.
\end{aligned}
\end{equation}
They satisfy
\begin{equation*}
\begin{aligned}
 |(H_a(t)-1)/t-H'_a(0)|&\le B_a(t),\\
 |\E[q_a(t)q_b(t)]/(2t)-h_{ab}|&\le B_{ab}(t).
\end{aligned}
\end{equation*}
No adjoint closure, pointwise generator cap or hidden mixing estimate is used; Appendix~\ref{app:cap} proves the bounds.

At each of $K_{\mathrm{lag}}\ge1$ predeclared positive lags, collect $n$ independent stationary endpoint experiments. Observe raw complex values $Z_{a,s}=z_a(X_s)+\xi_{a,s}$, $s=0,t$. Conditional on the latent endpoints, errors across modes and endpoint times are independent, have complex mean zero, and satisfy known $|\xi_{a,s}|\le\eta_a$. Within each declared lag group, the $n$ complete endpoint replicas are independent. Statistics from different edges within a replica, and the collections used at different lags, may be dependent. Phase extraction, renormalization, blur, biased or correlated errors, and unbounded detector noise are not covered by this model.

Let $\widetilde q_a=\operatorname{Im}(Z_{a,t}\bar Z_{a,0})$, $\widetilde v_a=1-\operatorname{Re}(Z_{a,t}\bar Z_{a,0})$. Their means and those of $\widetilde q_a\widetilde q_b$ are unbiased for the corresponding latent finite-lag quantities. With $M_a=(1+\eta_a)^2$, $\nu_a=2\eta_a^2+\eta_a^4$, and $p_a=\min(1,2c_at)$, valid variance caps are
\begin{equation}\label{eq:variances}
\begin{aligned}
 w_a&=\min(M_a^2,p_a+\nu_a),\\
 w_{ab}&=\min\{(M_aM_b)^2,\ \min(p_a,p_b)\\
 &\hspace{5.5em}+\nu_bp_a+\nu_ap_b+\nu_a\nu_b\}.
\end{aligned}
\end{equation}
Each centered single statistic is bounded by $2M_a$; the centered pair statistic is bounded by $2M_aM_b$.

Set $J_c=K_{\mathrm{lag}}(2m+|E|)$ and $x=\log(2J_c/\alpha)$ for $0<\alpha<1$. A raw-mean Bernstein radius with variance cap $w$ and centered bound $2M$ is
\begin{equation}\label{eq:bernstein}
 R_B(M,w)=\sqrt{2wx/n}+\frac{4Mx}{3n}.
\end{equation}
Hoeffding gives $R_H=M\sqrt{2x/n}$, and Chebyshev gives $R_C=\sqrt{J_cw/(\alpha n)}$. At $w=0$ the mean is deterministic and $R_C=0$. Choose the smallest using only the declared constants before observing data. Divide by $t$ for $\lambda_a,b_a$, or by $2t$ for $h_{ab}$, and add~\eqref{eq:capbias}. A union bound gives simultaneous coverage at least $1-\alpha$ for all these intervals. Intersections over the fixed lag grid retain coverage. This guarantee is for each planned $n$, not optional stopping or an uncharged continuum of lags.

On coverage, the physical point is feasible in~\eqref{eq:sdp} with the interval constraints. Its exact infimum is therefore a lower bound on $\sigma$; physical sharpness of this uncertainty optimization is not asserted. One may also impose $\lambda_a\ge0$ and $\lambda_a^2+b_a^2\le c_a^2$. A floating primal objective is not a lower certificate. Use a rigorously verified dual or an analytic certificate such as~\eqref{eq:interval}. Inconsistency or invalidated caps requires an inconclusive result and the trivial bound zero. Feasible intervals do not validate a cap. A known positive single-mode fallback is available only under separately retained exact calibrations.

\subsection{A diffusion-only moment refinement}
For a smooth diffusion under~\eqref{eq:cap},
\begin{equation}\label{eq:fourth}
 \E|z_a(X_t)-z_a(X_0)|^4\le36c_a^2t^2.
\end{equation}
Consequently the noiseless variance caps for $\widetilde v_a$ and $q_aq_b$ improve to $9c_a^2t^2$ and $36c_ac_bt^2$. The proof freezes the initial state, uses the diffusion chain rule, and obtains $y'\le12c_a\sqrt y$; it does not assume conditional stationarity. Appendix~\ref{app:diffusion} gives the argument and a jump counterexample.

At fixed $J_c,\alpha,c_a$ and predeclared $t=\tau/n$, Chebyshev then gives sufficient total radii
\begin{equation}\label{eq:rootn}
\begin{aligned}
 \lambda_a:&\quad\frac{3c_a\sqrt{J_c/\alpha}+\frac23c_a\sqrt{2c_a\tau}}{\sqrt n},\\
 h_{ab}:&\quad\frac{3\sqrt{c_ac_bJ_c/\alpha}+\frac13C_{ab}(\sqrt{2c_a}+\sqrt{2c_b})\sqrt\tau}{\sqrt n}.
\end{aligned}
\end{equation}
This lag schedule is for $\lambda$ and $h$. If $b$ is also unknown, its interval need not shrink at $t=\tau/n$; estimating it consistently with the displayed bounds requires a different predeclared lag schedule. The finite-grid confidence budget must cover any additional lags.

These are noiseless derivative-width bounds, not entropy-optimum convergence rates or minimax results. Confidence constants grow as $\sqrt{J_c/\alpha}$, and shrinking lags demand finer time resolution. Exact exponential calibration yields stronger $O(t)$ diffusion bias and a different root-$n$ schedule; Appendix~\ref{app:exact} keeps that stronger information contract separate. Positive noise bounds lead to other sufficient schedules, not necessary rate penalties.

\section{Calibration limits and the finite-lag alternative}\label{sec:alternative}
Physical response can identify the generator norm through derivative jets:
\begin{equation}\label{eq:jet}
 \norm{Lz_a}_2^2=-2\tr R'_{aa}(0)-\tr K''_{aa}(0).
\end{equation}
Uniform curve accuracy does not control those derivatives. C108 already gives a bounded unit-modulus rare-fast chain with fixed first-energy and visible-activity calibrations, bounded total activity, a uniform symmetric gap, convergent full physical curves, and diverging generator residual~\cite{c108}. Appendix~\ref{app:instability} adapts the mechanism to a rotating five-phase readout and a smooth diffusion with fixed uniform stationary density. These adaptations receive no claim to a new instability principle. They allow unbounded microscopic rates or upper mobility. They do not prove entropy itself unidentifiable.

The filtered C108 certificate uses a different quantity: a resolvent-smoothed residual, with calibrated first-order energy or an ideal-activity upper bound. Its general response guarantee is bin averaged. It neither supplies~\eqref{eq:cap} nor derives the present noisy-replica intervals. Both methods use the same physical energy-tilt response; the difference is the information supplied and the quantity certified.

For an entropy lower bound alone, derivative extrapolation can be avoided. Let $m(t)=\E q(t)$ and let $S(t)=\E[q(t)q(t)^\trans]$ be the raw second-moment matrix. The established endpoint-current inequality~\cite{raux}, together with endpoint-to-path relative-entropy contraction, gives
\begin{equation}\label{eq:endpoint}
 \begin{pmatrix}S(t)&m(t)\\m(t)^\trans&t\sigma/2\end{pmatrix}\succeq0.
\end{equation}
Thus $\sigma\ge(2/t)m^\trans S^+m$, with its range condition. This is a vector application of an existing finite-lag principle, not a new thermodynamic uncertainty relation. It requires no response, exponential fit or generator cap and does not estimate $\lambda,b,h$.

The same raw bounded-noise means estimate $m$, $r_a=1-\operatorname{Re}H_a$, and measured off-diagonal $S_{ab}$. Hoeffding intervals give simultaneous coverage without~\eqref{eq:cap}. The latent diagonal obeys $S_{aa}\le\min(1,2r_a)$, avoiding the unknown noise bias in $\widetilde q_a^2$. Pad the diagonal using the covered upper bound on $r_a$, and certify the corresponding block optimization. Each lag has different $m(t),S(t)$; one may select covered entropy bounds across lags, but not intersect those different population parameters as if they were equal.

For five modes with diagonal bound $d$ and absolute cycle-edge bound $e$,~\eqref{eq:dual} gives
\begin{equation}\label{eq:finitecertificate}
 U=\min\{25d,5[\sqrt5d+(5-\sqrt5)e]\},\qquad
 \sigma\ge\frac{2\ell^2}{tU},
\end{equation}
where $\ell$ is a covered lower bound on $|\sum_a m_a|$ and $U,t>0$. Degenerate or inconsistent cases return zero/inconclusive. Appendix~\ref{app:endpoint} gives the construction.

One preserved synthetic noiseless sample illustrates the comparison. With $n=20{,}000$, $\alpha=0.05$ and the preselected lag $t=0.0073514279$, derivative extrapolation yields approximately $2.0092$, while the finite-lag certificate gives $2.0504$ from the same five edge sampling events. Here $m$ and the latent diagonal remain exactly supplied by exponential calibration. This is a floating evaluation of one saved sample, not empirical coverage validation, universal dominance, or a performance demonstration of the fully data-driven cap-free procedure. No sample or lag was reselected for the comparison.

Exact wrapped data lead to the sharp completion theorem. Supplied caps support derivative intervals under the stated repeat experiment. If only a dissipation lower bound is needed, the finite-lag endpoint construction avoids those caps.

\section{Positioning, verification and remaining limits}\label{sec:verification}
The exact completion theorem is the central inverse result. Standard current inequalities, positive stencils, correlated-mobility witnesses and graph identities are credited where they enter. The statistical extension supplies a conservative phase-specific bias and variance accounting under explicit calibration and sampling assumptions. The finite-lag alternative and the calibration obstruction limit claims that derivative extrapolation is a generally preferred dissipation estimator.

An anonymous Evidence Press candidate already gives compensated gating for fixed correlations with arbitrarily weak dissipation~\cite{evidencepress}. Appendix~\ref{app:overlap} derives its physical-response implication without attributing that extra theorem to the source. Its zero/large-amplitude readout violates unit support. The source's relationship to this project remains unresolved; it is not independent validation. Single-mode phase and localization results also have predecessors~\cite{gu}. The recorded source comparisons do not constitute exhaustive priority clearance.

\balance
The accompanying Lean checkpoint contains ten positive source modules and 67 named theorem declarations, including two unchanged inherited modules. A fresh local build accepts all ten; five deliberately false controls fail on their false goals. The verified scope is finite weighted Gram algebra, strict diagonal padding, directional certificates, the five-cycle sum of squares, finite-weight variance/Chebyshev and noise calculations, and conditional interval composition. The five-cycle coefficient is specified by $s^2=5$, $s\ge0$; its identification with $\sqrt5$ remains analytic. Probability interpretations require normalized nonnegative weights, and sample-mean variance uses explicit cross-moment hypotheses. These are not proofs of the physical generator, entropy, diffusion chain rule, concentration theorem for the full experiment, or a total inference algorithm. The source map and standard-axiom audit make the boundary explicit. This local replay is not clean-machine dependency validation.

Exact-arithmetic witnesses, small-matrix diagnostics and deterministic plotting scripts support the examples. Earlier research runs are preserved as earlier evidence, not relabeled as new execution; the saved sample is synthetic. Independent internal AI critiques and formal kernel checks serve different roles, and neither establishes publication-level priority or external human peer review.

Several questions remain separate: obtaining valid caps experimentally, handling dependent trajectories with adequate mixing information, correlated or unbounded detector errors, finite acquisition cost, optimal rates, fixed microscopic resources, and nonconstant amplitudes. More precise prior knowledge can raise the compatible dissipation floor. The infimum inferred from partial data should not be identified with the hidden model's actual entropy production.

\section*{Research method, contributions and availability}
Mark Gladden directed this research at EQP AI. OpenAI models contributed to derivations, code, literature comparison, criticism, formalization and manuscript preparation. Internal AI criticism is not external human peer review. Established mathematical and physical methods are attributed in the text; citation implies neither participation nor endorsement. The author acknowledges the contributors to Lean and mathlib.

The private review package contains editable sources, analytic figure assets and generation code, the preserved research lineage, scoped formal sources and source-bound build records. Full analytic proofs follow below. New third-party primary texts are not redistributed in the manuscript package. Public deposition and clean-machine formal dependency validation remain separate release tasks; no such completion is claimed here.

\clearpage\nobalance\onecolumn\appendix
\section{Physical response normalization}\label{app:response}
For a real readout $Y_v$, the diffusion perturbation has generator derivative $L'_v=(D_X\nabla Y_v)\cdot\nabla$. Its forward action on the stationary density is
\begin{equation}
 \frac{(L'_v)^\dagger\pi}{\pi}=-\pi^{-1}\operatorname{div}(\pi D_X\nabla Y_v)=-L_sY_v.
\end{equation}
Pairing this source with $P_tY_u$ gives~\eqref{eq:response}. For a chain, $k'_{ij}=k_{ij}(Y_{v,j}-Y_{v,i})/2$, and at state $i$,
\begin{equation}
 \frac{((L'_v)^\dagger\pi)_i}{\pi}
 =\frac12\sum_{j\ne i}\left(\frac{\pi_jk_{ji}}{\pi_i}+k_{ij}\right)(Y_{v,i}-Y_{v,j})=-(L_sY_v)_i.
\end{equation}
Neither calculation assumes detailed balance. The factor one half in the rate tilt fixes the response normalization. All derivatives and integrations below are legitimate for finite chains; for the diffusion class, smoothness, compactness and positive stationary density give the required generator domains and integration by parts.

\section{Current lower bound and diffusion completion}\label{app:completion}
Orient each allowed chain edge once and set $a_e=\pi_i k_{ij}$, $a_{\bar e}=\pi_j k_{ji}$, $j_e=a_e-a_{\bar e}$, $T_e=a_e+a_{\bar e}$, and $q_{e,a}=\operatorname{Im}(\bar z_a(i)z_a(j))$. Regrouping the initial correlation slopes by unordered edges gives
\begin{equation}
 b=\sum_e j_eq_e,\qquad \lambda_a=\sum_eT_e[1-\operatorname{Re}(\bar z_a(i)z_a(j))],\qquad
 G=\frac12\sum_eT_eq_eq_e^\trans.
\end{equation}
A one-jump expansion gives $h_{ab}=G_{ab}$. Unit modulus gives $G_{aa}\le\lambda_a$. The physical entropy satisfies
\begin{equation}\label{eq:pseudo}
 \sigma=\sum_ej_e\log\frac{a_e}{a_{\bar e}}
 \ge \sigma_0:=2\sum_e\frac{j_e^2}{T_e}.
\end{equation}
Weighted Cauchy--Schwarz gives $(u^\trans b)^2\le\sigma_0u^\trans Gu$ for every real $u$. Equivalently the block with $G,b,\sigma_0$ is positive semidefinite, including the kernel/range condition. Adding diagonal slack and increasing the last diagonal to $\sigma$ proves the lower bound $V\le\sigma$.

For a diffusion write $L=L_s+v\cdot\nabla$, with $L_s=\pi^{-1}\operatorname{div}(\pi D_X\nabla)$ and $\operatorname{div}(\pi v)=0$. The real one-form $\alpha_a=\operatorname{Im}(\bar z_a\,dz_a)$ is global even when a real-valued phase is not; $dz_a=iz_a\alpha_a$. The identities are
\begin{equation}
 G_{ab}=\E[\alpha_a^\trans D_X\alpha_b],\quad G_{aa}=\lambda_a,\quad
 b_a=\E[\alpha_a\cdot v],\quad \sigma=\E[v^\trans D_X^{-1}v].
\end{equation}
Quadratic variation identifies the off-diagonal derivatives with $G_{ab}$. Cauchy--Schwarz proves the same block inequality. This lower proof uses support and initial slopes, not all of~\eqref{eq:target}, and does not require the observed process alone to be Markov.

For the upper bound, the torus model~\eqref{eq:torus} has product-uniform stationary law and, for every integer vector $n$,
\begin{equation}
 L e^{in\cdot\theta}=(-n^\trans Dn+i n\cdot b)e^{in\cdot\theta},\qquad L_sz_a=-D_{aa}z_a.
\end{equation}
Fourier orthogonality proves the entire prescribed $K$, including zero cross blocks; the physical response identity proves the entire $R$. Quadratic variation gives $h_{ab}=D_{ab}$, and the current velocity is $b$, giving cost $b^\trans D^{-1}b$. Different compatible models may use different mobility tensors and forces; these are not supplied data.

Fix a feasible $D_0\succ0$ and $s_0=b^\trans D_0^{-1}b$. Restrict~\eqref{eq:sdp} to $0\le s\le s_0$. Positive semidefiniteness bounds $|D_{ab}|\le\sqrt{\lambda_a\lambda_b}$, so the feasible set is compact and has an optimizer $(D_*,V)$. Mixing whole blocks gives $D_\eta=(1-\eta)D_*+\eta D_0\succ0$ and
\begin{equation}\label{eq:regularize}
 V\le b^\trans D_\eta^{-1}b\le(1-\eta)V+\eta s_0\longrightarrow V\quad(\eta\downarrow0).
\end{equation}
Every supplied entry is preserved at every positive $\eta$. The witnesses all have the same product-uniform one-time law. Thus the infimum is also unchanged if one retains only unit support, the initial slopes and measured $h$, or instead requires the stronger full one-time law. This sandwich argument does not extend to arbitrary amplitude budgets.

\section{Exact finite-chain construction and feasibility}\label{app:chains}
\subsection{Positive integer-direction reserves}
Every real symmetric $D\succ0$ has a finite representation
\begin{equation}\label{eq:stencil}
 D=\sum_{v\in\mathcal S}w_vvv^\trans,\qquad w_v>0,\quad v\in\Z^m\setminus\{0\},
\end{equation}
with positive reserves on every $e_a$ and $e_a+e_b$. To see this, put $\gamma=\lambda_{\min}(D)/2$ and factor $D-\gamma I=LL^\trans$. Approximate $L$ by a rational matrix $Q$ so that $R=D-QQ^\trans$ satisfies $|R_{ab}-\gamma\delta_{ab}|<\gamma/(8m)$. Rational columns have a common integer denominator and supply integer outer products with positive weights. Put $r=\gamma/(2m)$. For each $a<b$, give $e_a+e_b$ and $e_a-e_b$ weights $(r+R_{ab})/2$ and $(r-R_{ab})/2$. Give $e_a$ weight $R_{aa}-(m-1)r$. All are positive and sum entrywise to $R$. Omit zero columns, choose one representative of each sign pair, retaining $e_a$ and $e_a+e_b$ as the representatives of the reserved directions, and aggregate duplicate directions. The $m=1$ argument uses only the coordinate reserve. Positive directional decompositions are established discretization tools~\cite{fehrenbach,ngo}; the reserve is used here for exact correction.

\subsection{Triangular correction of all real constraints}
Fix $D$ and its finite stencil before choosing $N$. Set $\varepsilon=2\pi/N$ and require $N>\max(2,4\max_{v,a}|v_a|)$. Signed directions are nonzero, distinct modulo $N$, and not self-reversing. Define
\begin{equation}
 F_{aa}(\varepsilon,v)=\frac{2(1-\cos(\varepsilon v_a))}{\varepsilon^2},\qquad
 F_{ab}(\varepsilon,v)=\frac{\sin(\varepsilon v_a)\sin(\varepsilon v_b)}{\varepsilon^2}\quad(a<b).
\end{equation}
These extend continuously at zero to $v_av_b$ with error $O(\varepsilon^2)$ for each fixed direction. Starting from $w_v$, correct the weight on $e_a+e_b$ by
\begin{equation}
 \Delta_{ab}=\frac{D_{ab}-\sum_vw_vF_{ab}(\varepsilon,v)}{(\sin\varepsilon/\varepsilon)^2}.
\end{equation}
That direction affects exactly one off-diagonal pair, so all off-diagonal targets are corrected simultaneously. After these changes, correct coordinate $e_a$ by its remaining diagonal residual divided by $2(1-\cos\varepsilon)/\varepsilon^2$. Coordinate directions do not affect off-diagonals. The resulting weights $w_v(\varepsilon)$ obey every target equation exactly and remain positive for sufficiently large $N$, since the finite set of corrections is $O(\varepsilon^2)$. This matches every off-diagonal of the chosen completion, not just measured entries. The cosine damping diagonal is not the sine-increment Gram diagonal.

\subsection{Force-aligned drift correction and entropy}
Let $f=D^{-1}b$. Start with $c_v^0(\varepsilon)=w_v(\varepsilon)v\cdot f$. The drift $b^0=\sum_vc_v^0\sin(\varepsilon v)/\varepsilon$ equals $b+O(\varepsilon^2)$. Correct $c_{e_a}$ by $(b_a-b_a^0)/(\sin\varepsilon/\varepsilon)$, leaving all other $c_v$ fixed. Then
\begin{equation}
 \sum_vc_v(\varepsilon)\frac{\sin(\varepsilon v)}{\varepsilon}=b,
 \quad c_v(\varepsilon)\longrightarrow w_vv\cdot f.
\end{equation}
Set $A_v=2w_v(\varepsilon)/\varepsilon^2$, $d_v=c_v(\varepsilon)/\varepsilon$, and $k_v^\pm=(A_v\pm d_v)/2$. The total rates are order $\varepsilon^{-2}$ with positive leading coefficients; differences are order $\varepsilon^{-1}$. Thus both rates are positive for sufficiently fine mesh. No mesh threshold uniform near a singular completion is claimed.

On $(\Z/N\Z)^m$, jump by $\pm v$ at rates $k_v^\pm$. Coordinate jumps ensure irreducibility; uniform product measure is stationary. For $z_a(x)=e^{i\varepsilon x_a}$,
\begin{equation}
 \frac{Lz_a}{z_a}=\sum_v[A_v(\cos(\varepsilon v_a)-1)+i d_v\sin(\varepsilon v_a)]
 =-\lambda_a+i b_a.
\end{equation}
The adjoint swaps directions, so $L_sz_a=-\lambda_a z_a$. Discrete Fourier orthogonality for $N>2$ gives real variance $I/2$ per mode and zero cross blocks. The complete target $K,R$ follows, under the same physical probe. A one-jump calculation gives $h_{ab}=\frac12\sum_v A_v\sin(\varepsilon v_a)\sin(\varepsilon v_b)=D_{ab}$. At each finite $N$, multi-jump probabilities contribute only higher-order terms to the derivative; no interchange with $N\to\infty$ is needed.

There are $N^m$ undirected edges per direction and mass $N^{-m}$ per state. Nonaliasing therefore gives the exact physical cost
\begin{equation}
 \sigma_N=\sum_vd_v\log\frac{A_v+d_v}{A_v-d_v}
 =\sum_v\frac{2c_v(\varepsilon)}{\varepsilon}
  \operatorname{atanh}\frac{\varepsilon c_v(\varepsilon)}{2w_v(\varepsilon)}
 \longrightarrow\sum_vw_v(v\cdot f)^2=b^\trans D^{-1}b.
\end{equation}
The force-aligned leading bias is essential for this quadratic limit. Entropy-convergent approximations and related force alignment are prior art~\cite{nartallo}; the retained addition is exact simultaneous wrapped-data matching. For a singular optimum, first fix the positive regularization in~\eqref{eq:regularize}, then choose a sufficiently fine finite grid, then let the regularization decrease. This proves the finite-chain upper infimum without exchanging limits.

\subsection{Necessity, nonattainment and an activity consequence}
For any compatible finite chain, unit support gives the termwise identity~\eqref{eq:strictslack}. Since $\lambda_a>0$, at least one positive-traffic edge has a nonzero phase chord for that coordinate, and its slack is strictly positive. A nonnegative Gram form plus a strictly positive diagonal is positive definite. This completion preserves every supplied off-diagonal, proving necessity. The construction proves sufficiency for any specified $b$.

If $b\ne0$, some $j_e\ne0$. The scalar inequality in~\eqref{eq:pseudo} is strict on that edge, because bidirectionality gives $|j_e|<T_e$. Thus every finite chain has $\sigma>\sigma_0\ge V$. If $b=0$, choose any positive completion and set all differences $d_v=0$ after the real corrections; the reversible chain attains zero.

For total stationary jump activity $\mathcal A=\sum_eT_e>0$, write $x_e=j_e/T_e$. The known thermodynamic-kinetic inequality~\cite{hasegawa} implies, already by $x\operatorname{atanh}x\ge x^2+x^4/3$ and weighted Cauchy--Schwarz,
\begin{equation}
 \sigma\ge\sigma_0+\frac{\sigma_0^2}{6\mathcal A}\ge V+\frac{V^2}{6\mathcal A}.
\end{equation}
Consequently $\sigma\le V+\delta$ with $V>0$ requires $\mathcal A\ge V^2/(6\delta)$. This is a standard inequality applied to the present optimum, not a sharp activity-constrained envelope or a new uncertainty relation.

\section{Graph formulas and the five-cycle}\label{app:graph}
In the empty graph, every principal two-by-two block forces $s\ge b_a^2/\lambda_a$. The witness stated after~\eqref{eq:empty} gives the reverse inequality; $b=0$ is immediate. The known identity and unique-maximizer mechanism are credited to Ref.~\cite[Appendix B]{frane}.

For equal parameters, write $D=\lambda C$ and $s=(\beta^2/\lambda)t$. The normalized constraints are $[\begin{smallmatrix}C&\one\\\one^\trans&t\end{smallmatrix}]\succeq0$, $C_{aa}=1$, and $C_{ab}=0$ on measured edges. For a nonempty graph, an edge forces $t\ge2$. Schur complementation gives
\begin{equation}
 Z=\frac{tC-\one\one^\trans}{t-1}\succeq0,\qquad Z_{aa}=1,\qquad Z_{ab}=-\frac1{t-1}\quad(ab\in E).
\end{equation}
Conversely, this strict vector coloring reconstructs $C=((t-1)Z+\one\one^\trans)/t$. Its optimum is the established $\vartheta(\overline G)$~\cite{karger,feige}; the empty graph has value one separately. For a chordal graph and positive-definite specified maximal-clique matrices $D_Q$, adjoining the $b$ vertex preserves chordality. The positive-definite completion theorem~\cite{grone} then gives
\begin{equation}
 V=\max_{Q\text{ maximal clique}}b_Q^\trans D_Q^{-1}b_Q.
\end{equation}
Indeed principal blocks give the lower bound, while any strictly larger $s$ makes each augmented clique block positive definite and hence completable. Taking the infimum proves the formula.

For $C_5$, average the full feasible block over rotations and reflections. At zero edge values the completion is $C=I+xA_{\overline{C_5}}$. Put $\rho=(\sqrt5-1)/2$, $\phi=(1+\sqrt5)/2$. Its eigenvalues are $1+2x$, $1-\phi x$ twice, and $1+\rho x$ twice. Positivity gives $x\le\rho$; the range condition requires $1+2x>0$, and the cost is at least $5/(1+2x)\ge\sqrt5$. Equality holds at $C_*=I+\rho A_{\overline{C_5}}$. Positive mixtures $(1-\eta)C_*+\eta I$ realize costs $5/[(1-\eta)\sqrt5+\eta]$ approaching the infimum.

For edge intervals, symmetry gives a common edge $r\in[-\epsilon,\epsilon]$ and chord $x$. The nonconstant eigenvalues are $1+\rho r-\phi x$ and $1-\phi r+\rho x$, each twice. The first implies $x\le\rho+(1-\rho)r$, hence the constant eigenvalue is at most $\sqrt5+(5-\sqrt5)\epsilon$. The witness $C_\epsilon=(1-\epsilon)C_*+\epsilon\one\one^\trans$ proves equality in~\eqref{eq:interval}; positive mixing with $I$ and Theorem~\ref{thm:completion} provide physical sequences. Cross multiplication against $2/(1+\epsilon)$ leaves $(5-2\sqrt5)(1-\epsilon)>0$.

The dual matrix~\eqref{eq:dual} has eigenvalues zero three times and $5(\sqrt5-1)/2$ twice. There is also an explicit sum-of-squares proof. For $s^2=5$, $s\ge0$, let
\begin{equation}
 Q_s=sI+\tfrac12(5-s)A_{C_5}-\one\one^\trans.
\end{equation}
Direct multiplication gives $Q_s^2=[5(s-1)/2]Q_s$, and $s>1$. Therefore $x^\trans Q_sx=\norm{Q_sx}^2/[5(s-1)/2]\ge0$. The scoped Lean result verifies this polynomial identity and its finite Gram-sum consequences. General positive-semidefinite factorization and the spectral arguments above remain analytic.

The Gaussian process with the same $K$ is a product of two-dimensional Ornstein--Uhlenbeck processes, each with diffusion $\lambda I/2$ and rotational current $\beta JY$. Its entropy rate is $2\beta^2/\lambda$ per mode, and its physical response also satisfies $R=\lambda K$. It fails unit support and lies on a noncompact Euclidean state space. Its value is therefore not a lower bound on the present phase class.

\section{Supplied-cap semigroup bounds}\label{app:cap}
Use $\Gamma(f,g)=L(fg)-fLg-gLf$. Unit support yields
\begin{equation}
 \Gamma(z_a,\bar z_a)=-2\operatorname{Re}(\bar z_aLz_a)\ge0,
 \qquad \norm{\Gamma(z_a,\bar z_a)}_2\le2c_a.
\end{equation}
The pointwise carr\'e-du-champ Cauchy inequality, followed by stationary Cauchy--Schwarz, gives $\norm{\Gamma(z_a,z_b)}_2,\norm{\Gamma(z_a,\bar z_b)}_2\le2\sqrt{c_ac_b}$. Multiplication by a unit readout preserves the norm, so the product rule gives $\norm{Lg_\pm}_2\le C_{ab}$ for $g_+=z_az_b$, $g_-=z_a\bar z_b$. No pointwise bound on $Lz_a$ is inferred from its $L^2$ cap.

Stationarity and contraction give $|H'_a(s)|\le c_a$ and
\begin{equation}
 d_a(s)^2:=\E|z_a(X_s)-z_a(X_0)|^2=2[1-\operatorname{Re}H_a(s)]\le2c_as.
\end{equation}
For any smooth unit-modulus $g$, stationarity gives the useful identity
\begin{equation}\label{eq:semigroupidentity}
 H'_g(s)-H'_g(0)=\E[Lg(X_s)(\bar g(X_0)-\bar g(X_s))].
\end{equation}
The endpoint-law Cauchy inequality bounds this by $\norm{Lg}_2$ times the chord norm. For either product $g_\pm$, the chord norm is at most $d_a+d_b$, by the unit-product identity and Minkowski. Integrating and using
\begin{equation}
 \E[q_aq_b]=\tfrac12\operatorname{Re}(H_{g_-}-H_{g_+})
\end{equation}
proves~\eqref{eq:capbias}, including its factor $1/(2t)$. Also $\lambda_a\ge0$ by the Dirichlet identity and $\lambda_a^2+b_a^2\le c_a^2$ by Cauchy--Schwarz. At $c_a=0$ the corresponding derivatives vanish; no displayed construction divides by $c_a$.

\section{Noise moments, confidence and derivative propagation}\label{app:noise}
Condition on the latent endpoints and expand
\begin{equation}
 Z_{a,t}\bar Z_{a,0}-z_{a,t}\bar z_{a,0}
 =z_{a,t}\bar\xi_{a,0}+\xi_{a,t}\bar z_{a,0}+\xi_{a,t}\bar\xi_{a,0}.
\end{equation}
The three terms have zero conditional means and pairwise zero complex cross second moments. Their squared norms sum to at most $2\eta_a^2+\eta_a^4=\nu_a$. Thus either real or imaginary noise residual has zero conditional mean and second moment at most $\nu_a$. Conditional independence across modes gives
\begin{equation}
 \E[(\widetilde q_a\widetilde q_b)^2]
 \le\E[(q_aq_b)^2]+\nu_b\E q_a^2+\nu_a\E q_b^2+\nu_a\nu_b.
\end{equation}
Unit phase gives $\E q_a^2\le\min(1,2c_at)=p_a$, and $\E[(q_aq_b)^2]\le\min(p_a,p_b)$. For the real statistic, $\Var(1-\cos\Delta_a)=\Var(\cos\Delta_a)\le1-(\E\cos\Delta_a)^2\le2(1-\E\cos\Delta_a)\le2c_at$, and separately $\Var(\cos\Delta_a)\le1$. This does not assert $(1-\cos u)^2\le1$. Each raw real statistic lies in an interval of length $2M_a$, and the pair statistic in $[-M_aM_b,M_aM_b]$. These facts prove~\eqref{eq:variances} and the centered range bounds.

For a mean of $n$ independent variables with variance at most $w$ and centered range $2M$, Bernstein bounds the two-sided tail at level $r$ by $2\exp[-nr^2/(2w+4Mr/3)]$. The radius~\eqref{eq:bernstein} is conservative: write $a=\sqrt{2wx/n}$ and $c=4Mx/(3n)$; then $(a+c)^2-a^2-c(a+c)=ac\ge0$. Hoeffding and Chebyshev give the alternatives in the text. Choosing one radius deterministically incurs one failure budget, not three. A choice optimized using observed data would require a separate argument.

For $J_c$ means, the union bound requires no independence between edges or lag groups. Dividing by the positive lag and adding the deterministic bias gives the derivative intervals. The real statistic estimates $1-\operatorname{Re}H_a$, so its divided limit is $\lambda_a$; the imaginary statistic gives $b_a$. Pointwise coverage for each fixed planned $n$ does not give simultaneous coverage over all sample sizes.

The physical Gram lower bound in Appendix~\ref{app:completion} remains valid without exponential calibration. On coverage it supplies a feasible padded block for the uncertain-parameter SDP. One may encode $\lambda_a^2+b_a^2\le c_a^2$ by $[\begin{smallmatrix}c_a+\lambda_a&b_a\\b_a&c_a-\lambda_a\end{smallmatrix}]\succeq0$, together with $\lambda_a\ge0$. Minimizing over a set containing the true point can only lower the certified objective; this is not a theorem that every uncertainty-set optimizer is physically realizable. A primal feasible numerical objective has the wrong direction for a lower certificate. Numerical feasibility does not establish external calibration, and a numerical infeasibility flag is not an exact inconsistency proof.

\section{Diffusion fourth moments and fixed-confidence widths}\label{app:diffusion}
For one unit readout write $\alpha=\operatorname{Im}(\bar z\nabla z)$ and $\lambda_{\rm loc}=\alpha^\trans D_X\alpha=-\operatorname{Re}(\bar zLz)\le|Lz|$. Fix the initial readout value $z_0$, and regard $r(x)=|z(x)-z_0|^2$ and $q(x)=\operatorname{Im}(z(x)\bar z_0)$ as functions of the current state. The diffusion convention is $\Gamma(f,g)=2\nabla f^\trans D_X\nabla g$. Unit support gives
\begin{equation}
 |Lr|\le2|Lz|,\qquad \nabla r=2q\alpha,\qquad
 \Gamma(r,r)=8q^2\lambda_{\rm loc}\le8r|Lz|.
\end{equation}
Consequently $L(r^2)=2rLr+\Gamma(r,r)\le12r|Lz|$. For the random initial state, apply the generator only to the second argument of $|z(x)-z(x_0)|^4$, freezing $x_0$ before integrating it against $\pi$. Smooth compactness justifies differentiation, and stationarity controls the marginal norm of $Lz(X_t)$, not a norm conditioned on $X_0$. Thus $y(t)=\E|z(X_t)-z(X_0)|^4$ satisfies $y(0)=0$ and $y'\le12c\sqrt y$.

For $\delta>0$, differentiate $\sqrt{y+\delta}$ to obtain an upper derivative bound $6c$. Integration gives $\sqrt{y(t)+\delta}\le\sqrt\delta+6ct$; letting $\delta\downarrow0$ proves~\eqref{eq:fourth}. Since $q^4\le r^2$ and $1-\operatorname{Re}(z_t\bar z_0)=r/2$,
\begin{equation}
 \E q^4\le\min(1,36c^2t^2),\qquad
 \Var(1-\operatorname{Re}(z_t\bar z_0))\le\min(1,2ct,9c^2t^2).
\end{equation}
Cauchy--Schwarz gives $\E[(q_aq_b)^2]\le36c_ac_bt^2$. With the same instrument model, replace the single real-statistic variance by
\begin{equation}
 w_{\lambda,a}=\min\{M_a^2,\min(1,2c_at,9c_a^2t^2)+\nu_a\},
\end{equation}
and replace the first latent term in $w_{ab}$ by $\min(p_a,p_b,36c_ac_bt^2)$. The $b_a$ variance cap is unchanged. The resulting Chebyshev sampling radii in derivative units are at most $3c_a\sqrt{J_c/(\alpha n)}$ and $3\sqrt{c_ac_bJ_c/(\alpha n)}$ when the noise bounds are zero. Adding the unchanged bias at $t=\tau/n$ gives~\eqref{eq:rootn}. For each $n$, the grid $t_k(n)=\tau_k/n$ is selected before data, with fixed positive $\tau_k$ and fixed $K_{\mathrm{lag}}$.

At this schedule the displayed unknown-drift intervals need not shrink. For an elementary stationary rotor with $\lambda>0$, $\Var(q(t))=2\lambda t+O(t^2)$, so $\Var(\overline q/t)\to2\lambda/\tau$ at $t=\tau/n$. The finite-grid budget can instead include a separate predeclared lag schedule for $b$.

This locality argument fails for jumps. In a symmetric two-state chain flipping at rate $\kappa$, take $z=\pm1$. Then $c=2\kappa$ but $\E|z_t-z_0|^4=8(1-e^{-2\kappa t})=16\kappa t+O(t^2)$, contradicting a universal $36c^2t^2$ chord bound at short lags. The failure is the diffusion gradient estimate, not the general product identity defining $\Gamma$.

For the supplied-cap procedure with fixed constants, the generic noiseless $b$ width has sufficient order $n^{-1/4}$; a positive single-mode noise bound gives $n^{-1/6}$. For pair derivatives, one positive noise bound permits $n^{-1/4}$, and two permit $n^{-1/6}$. In the generic chain class, noiseless pairs also have the displayed sufficient $n^{-1/4}$ order. For known smooth diffusions, noiseless $\lambda,h$ instead admit~\eqref{eq:rootn}. Bernstein alone gives the weaker sufficient $n^{-1/3}$ order for these latter two targets at $t\asymp n^{-2/3}$ because of its range term. These are upper bounds for particular conservative procedures; positive upper noise bounds do not imply positive realized variance. No minimax claim, entropy-SDP rate, equal-cost comparison or time-uniform guarantee follows.
\section{What exact exponential calibration additionally gives}\label{app:exact}
For real readout vector $Y$, write $C=K(0)\succ0$, $K_1=K'(0)$, $K_2=K''(0)$, $R_1=R'(0)$, and $A=K_1C^{-1}$. The physical response identity gives
\begin{equation}\label{eq:residual}
 \E|LY-AY|^2=-2\tr R_1-\tr K_2-\tr(K_1C^{-1}K_1^\trans).
\end{equation}
Indeed $-2\tr R_1=\sum_u\norm{LY_u}_2^2+\sum_u\ip{LY_u}{L^*Y_u}$; the last sum is $\tr K_2$. Subtracting the orthogonal projection of $LY$ on $Y$ proves the identity. Omitting the projection term for one complex readout gives~\eqref{eq:jet}. Centering leaves $K_1,K_2,R_1$ and the generator-norm identity unchanged. It generally changes $C$, $A$ and the projection residual; in~\eqref{eq:residual}, $C$ and $A$ must correspond to the chosen centered or uncentered readout.

The exact blocks~\eqref{eq:target} make the residual zero, so $Lz_a=(-\lambda_a+i b_a)z_a$. Positive stationary mass in a finite chain, or smoothness and positive density for a diffusion, yields the pointwise equality. This is forward closure only. It does not imply $L^*z_a=(-\lambda_a-i b_a)z_a$ or $L_sz_a=-\lambda_a z_a$ for every compatible hidden model. Those stronger identities hold for the explicit torus witnesses and cannot be inserted into a general second-order semigroup argument.

Unit support now gives $\Gamma(z_a,\bar z_a)=2\lambda_a$ pointwise. Put $\Lambda=\lambda_a+\lambda_b$ and
\begin{equation}
 C_\pm=\sqrt{\Lambda^2+(b_a\pm b_b)^2}+2\sqrt{\lambda_a\lambda_b}.
\end{equation}
The product rule yields $\norm{Lg_\pm}_\infty\le C_\pm$. In~\eqref{eq:semigroupidentity}, the expected product chord is at most $d_a+d_b$, with $d_a(s)=\sqrt{2[1-e^{-\lambda_as}\cos(b_as)]}\le\sqrt{2\lambda_as}+|b_a|s$. Integration therefore gives the uniform chain/diffusion pair bias
\begin{equation}\label{eq:exactchainbias}
 B_{{\rm gen},ab}(t)=(C_++C_-)\left[
 \frac{\sqrt{2\lambda_a}+\sqrt{2\lambda_b}}6\sqrt t+
 \frac{|b_a|+|b_b|}{8}t\right].
\end{equation}
No common hidden-rate or gap bound appears.

For a known smooth diffusion, closure also forces $\alpha_a^\trans D_X\alpha_a=\lambda_a$ pointwise. For every integer $k$, the diffusion chain rule gives $L(z_a^k)=(-k^2\lambda_a+ikb_a)z_a^k$. The marginal wrapped increment therefore has Fourier coefficients of a Gaussian with mean $b_at$ and variance $2\lambda_at$. Joint increments need not be Gaussian or independent, and hidden-coordinate elimination need not preserve the Markov property. Define
\begin{equation}
 p_a(t)=\frac{1-e^{-4\lambda_at}\cos(2b_at)}2,
 \quad r_a(t)=1-e^{-\lambda_at}\cos(b_at),
 \quad \mu_a(t)=e^{-\lambda_at}\sin(b_at).
\end{equation}
These are the exact marginal $\E q_a^2$, $\E(1-\cos\Delta_a)$ and $\E q_a$. If $c_{ab}(x)=\alpha_a^\trans D_X\alpha_b$, then $|c_{ab}|\le r:=\sqrt{\lambda_a\lambda_b}$ and $\E c_{ab}=h_{ab}$. Applying the diffusion product rule to the frozen-initial sine increments yields
\begin{equation}
 F'_{ab}=-\Lambda F_{ab}+b_a\E[\cos\Delta_a\sin\Delta_b]
 +b_b\E[\sin\Delta_a\cos\Delta_b]+2\E[c_{ab}(X_t)\cos\Delta_a\cos\Delta_b].
\end{equation}
Use $|F_{ab}|\le\sqrt{p_ap_b}$, $|\E[\cos\Delta_a\sin\Delta_b]|\le|\mu_b|+r_a$, and $|\cos\Delta_a\cos\Delta_b-1|\le1-\cos\Delta_a+1-\cos\Delta_b$. Then $|F'_{ab}(s)-2h_{ab}|\le G_{ab}(s)$, where
\begin{equation}
 G_{ab}=\Lambda\sqrt{p_ap_b}+|b_a|(|\mu_b|+r_a)+|b_b|(|\mu_a|+r_b)+2r(r_a+r_b).
\end{equation}
Thus $(2t)^{-1}\int_0^tG_{ab}(s)\,ds$ is a bias bound. For an explicit polynomial bound, $p_a\le2\lambda_as+b_a^2s^2$, $r_a\le\lambda_as+b_a^2s^2/2$, $|\mu_a|\le|b_a|s$, and weighted arithmetic--geometric mean give
\begin{equation}\label{eq:exactdiffbias}
 B_{{\rm diff},ab}(t)\le A_{ab}t/4+T_{ab}t^2/6,
\end{equation}
with
\begin{align}
 A_{ab}&=4\Lambda r+2|b_ab_b|+\lambda_a|b_a|+\lambda_b|b_b|,\\
 T_{ab}&=\frac{\Lambda r}{2}\left(\frac{b_a^2}{\lambda_a}+\frac{b_b^2}{\lambda_b}\right)
 +\frac{|b_a|^3+|b_b|^3}{2}+r(b_a^2+b_b^2).
\end{align}
The scalar $T_{ab}$ here is a bias coefficient, unrelated to edge traffic. These estimates use $G_{ab}(s)\le A_{ab}s+T_{ab}s^2$.

The Gaussian representative also gives
\begin{equation}
 \E q_a^4=\frac{3-4e^{-4\lambda_at}\cos(2b_at)+e^{-16\lambda_at}\cos(4b_at)}8
 \le Q_a(t):=12\lambda_a^2t^2+12\lambda_ab_a^2t^3+b_a^4t^4.
\end{equation}
Hence $\E[(q_aq_b)^2]\le\min(p_a,p_b,\sqrt{Q_aQ_b})$ without joint Gaussianity. Use this and the exact $p_a$ in the noise expansion. In the general chain/diffusion class instead use $p_a=\min(1,2[1-e^{-\lambda_at}\cos(b_at)])$ and latent pair cap $\min(p_a,p_b)$.

When $\lambda,b,K,R$ are exact supplied inputs and only $h$ is estimated, the event count is $K_{\mathrm{lag}}|E|$, not $K_{\mathrm{lag}}(2m+|E|)$. This formula assumes $E\ne\varnothing$; when no pairs are measured, there are no pair estimates and this confidence-budget formula is omitted. The Bernstein construction with~\eqref{eq:exactchainbias} permits sufficient pair widths $n^{-1/4}$ for zero or one noisy channel, and $n^{-1/6}$ for two positive noise bounds. For known smooth diffusions,~\eqref{eq:exactdiffbias} permits $n^{-1/2}$, $n^{-1/3}$ and $n^{-1/4}$ respectively, with lags proportional to $n^{-1/2}$, $n^{-1/3}$ and $n^{-1/4}$. All calibration, confidence, noise bounds and grid sizes are fixed in these asymptotics. These are sufficient rates, not optimality or acquisition-cost statements. The noiseless root-$n$ supplied-cap schedule in~\eqref{eq:rootn} uses finer $t\asymp n^{-1}$ resolution and polynomial confidence constants; no intrinsic sample-rate or cost separation is claimed.

For the normalized five-cycle, jointly covered edge intervals imply $|h_{ab}|\le\epsilon:=\max_{ab\in E}(|\widehat h_{ab}|+B_{ab}+R_{ab})$. At $\epsilon<1$,~\eqref{eq:interval} gives an analytic lower confidence certificate; otherwise the exact-calibration single-mode bound one remains available. That positive fallback is conditional on the stipulated exact latent calibration and physical class. It is unavailable if the drift is itself uncertain or the calibration is abandoned.

\section{Independent repeats cannot be replaced by one record}\label{app:dependence}
The need for stationary independent experiments is substantive. Choose two finite product-phase chains with identical fundamental $K,R$ but $h_{12}=+\rho$ and $-\rho$, for fixed $0<\rho<1$. Appendix~\ref{app:chains} supplies both on a common sufficiently fine grid. Add a hidden reversible gate, with stationary plus weight $q$, plus-to-minus rate $\kappa(1-q)$ and reverse rate $\kappa q$. Gate jumps do not change phase. Every visible fundamental character retains the same forward and symmetric eigenvalue, so the full $K,R$ is unchanged, while $h_{12}=(2q-1)\rho$ and the hidden relaxation rate is $\kappa$.

Compare $q=1/4$ and $q=3/4$. A maximal coupling of stationary gates, followed by common phase evolution while the gates agree, gives observed path-law total variation at most $1/2+\kappa T$ on horizon $T$. The two values of $h$ differ by $\rho$. The elementary two-point testing inequality therefore gives, for every estimator, at least one model with
\begin{equation}
 \mathbb P(|\widehat h-h|\ge\rho/2)\ge1/4-\kappa T/2.
\end{equation}
Arbitrarily dense observations on a fixed horizon do not produce a uniform independent-repeat guarantee when $\kappa$ is unrestricted.

A smooth diffusion version uses circles $(\theta_1,\theta_2,\phi)$, constant visible drift, visible diagonal mobility one, hidden mobility $\kappa>0$, and visible cross mobility either zero or $\rho f(\phi)$. Take $f(\phi)=e\exp(1/\cos\phi)$ where $\cos\phi<0$ and zero otherwise. It is smooth, belongs to $[0,1]$, and vanishes on $|\phi|\le\pi/2$. Both models have uniform stationary density and the same visible $K,R$, but their $h$ values differ by $\Delta=\rho\E f>0$.

Couple hidden Brownian paths and visible drivers. If $\phi_0\in[-\pi/4,\pi/4]$ and its lifted displacement remains below $\pi/4$, the observed paths coincide. The initial event has probability $1/4$. The nonnegative-submartingale maximal inequality bounds the exit probability by $32\kappa T/\pi^2$. The path-law overlap is therefore at least $(1/4)(1-32\kappa T/\pi^2)$, and some model has error at least $\Delta/2$ with probability at least $(1/8)(1-32\kappa T/\pi^2)$. For fixed $T$ this remains positive as $\kappa$ decreases. This is a mixing-free uniform obstruction, not a claim that a fixed ergodic model fails to converge as $T\to\infty$.

\section{Uniform curve accuracy and generator-norm instability}\label{app:instability}
The general rare-fast mechanism, including bounded unit-modulus readouts, fixed first-energy and visible-activity calibrations, and bounded total activity, is already in C108 DRE6~\cite{c108}. The following adaptation preserves a nonzero rotating phase target. It illustrates the cap requirement, without a new-mechanism or priority claim.

Let $j\in\{0,\ldots,4\}$, gate $g\in\{s,f\}$, and $z(j,g)=e^{2\pi ij/5}$. For an integer parameter $N\ge2$, put $\epsilon=N^{-3/2}$, $\lambda_s=1$, $\lambda_f=N$, with gate rates $Q_{sf}=\epsilon$, $Q_{fs}=1-\epsilon$. Its stationary law is $(1-\epsilon,\epsilon)$ and gap one. Let $\delta=2\pi/5$, $a_g=\lambda_g/(1-\cos\delta)$, $d=1/\sin\delta$, and phase step rates $k_g^\pm=(a_g\pm d)/2$. They are positive because $1<\cot(\delta/2)$. The chain is irreducible and bidirectional, with stationary law $\pi(j,g)=\pi_g/5$, and $Lz=(-\lambda_g+i)z$.

Put $\mu_N=\epsilon(N-1)$ and
\begin{equation}
 u_N(t)=\E\exp\left(-\int_0^t\lambda_{g(s)}\,ds\right),\qquad
 v_N(t)=\E\left[\lambda_{g(0)}\exp\left(-\int_0^t\lambda_{g(s)}\,ds\right)\right].
\end{equation}
The physical curves are $K_N=\operatorname{Rot}(t)u_N/2$ and $R_N=\operatorname{Rot}(t)v_N/2$. The target is $K_*=R_*=e^{-t}\operatorname{Rot}(t)/2$. Stationarity, $\lambda_g\ge1$ and $1-e^{-x}\le x$ give
\begin{equation}
 |u_N-e^{-t}|\le\mu_Nte^{-t},\qquad |v_N-e^{-t}|\le\mu_N(1+t)e^{-t}.
\end{equation}
Thus the uniform operator-norm errors are at most $\mu_N/(2e)$ and $\mu_N/2$, respectively. Nevertheless
\begin{equation}
 \norm{Lz}_2^2=2+\epsilon(N^2-1)\longrightarrow\infty.
\end{equation}
The symmetric gap is exactly one: conditional phase Dirichlet forms have gaps $\lambda_g\ge1$, and the gate form has gap one; conditional-variance decomposition and Jensen give a lower bound one for the full gap. A gate-only mean-zero eigenfunction attains it. State count, phase alphabet, observed stationary marginal and amplitude stay fixed. The hidden stationary law varies and microscopic rates are unbounded. No obstruction under a common upper rate bound and a positive lower bound on every hidden atom is claimed.

There is also a smooth fixed-density analogue. On the period-$2\pi$ two-torus $(\theta,\phi)$, take a fixed nonzero smooth bump $0\le\psi\le1$ supported in $(-1,1)$ and set
\begin{equation}
 \lambda_N(\phi)=1+N\psi(\phi/N^{-3/2}),\qquad D_X=\diag(\lambda_N,1),\qquad v=(1,0),\qquad z=e^{i\theta},
\end{equation}
with periodic smooth extension. Uniform density is stationary, the common ellipticity lower bound is one, and the symmetric gap is one by comparison with the torus Laplacian and the eigenfunction $\cos\phi$. There is no common upper mobility or coefficient-derivative bound. For $\rho_i=(2\pi)^{-1}\int_{-1}^1\psi^i$, one has $\mu_N=\rho_1N^{-1/2}$ and
\begin{equation}
 \norm{Lz}_2^2=2+2\rho_1N^{-1/2}+\rho_2N^{1/2}\longrightarrow\infty.
\end{equation}
The same Feynman--Kac argument along stationary hidden Brownian motion proves the same uniform curve bounds. This is an analytic construction, not a claim that a fixed-resolution numerical grid resolves the shrinking bump.

C108 DRE7~\cite{c108} instead controls $W_s^B=\operatorname{sym}(E^*(sI-L)^{-1}E)$ with $E=LF-FB^\trans$, for exactly centered, whitened finite-chain channels $F$ and a strictly dissipative reference $B$. Its identity uses filtered correlations, filtered physical responses or integrated linear susceptibility, and a genuine first Dirichlet-energy/activity cap. Small filtered energy controls smoothed residuals and bin-averaged response, while the infinitesimal residual can diverge. The first-energy cap does not bound $\norm{LF}$, and deterministic window/grid errors do not supply the present noisy-replica confidence model. Full unaveraged response control is a separate reversible scalar result. No automatic extension of that finite-chain theorem to all smooth diffusions or uncertain whitening is used here.

\section{Endpoint inequality and a cap-free confidence construction}\label{app:endpoint}
Let $P$ be the stationary endpoint law and $P^\top$ its swapped law. For an antisymmetric real observable $f=u\cdot q$, write densities $p,p^\top$ with respect to a common dominating measure. Symmetry and Cauchy--Schwarz give
\begin{equation}
 (\E_P f)^2\le\frac12\E_P f^2\int\frac{(p-p^\top)^2}{p+p^\top}.
\end{equation}
The scalar log inequality gives
\begin{equation}
 \KL(P\Vert P^\top)=\frac12\int(p-p^\top)\log\frac p{p^\top}
 \ge\int\frac{(p-p^\top)^2}{p+p^\top}.
\end{equation}
Endpoint projection contracts the stationary full-path relative entropy, so $\KL(P\Vert P^\top)\le t\sigma$. Absolute continuity follows in the stated bidirectional finite-chain or smooth elliptic classes. This proves $2(u\cdot m)^2\le t\sigma\,u^\trans Su$ for every $u$, and hence~\eqref{eq:endpoint}, including singular $S$: a kernel vector has $u\cdot q=0$ almost surely and therefore $u\cdot m=0$. The scalar finite-lag principle and its fourth-order normalization are established in Ref.~\cite{raux}; the vector statement is an application.

At each predeclared lag use the same bounded, conditionally independent raw-noise experiment as Section~\ref{sec:inference}. Hoeffding radii are
\begin{equation}
 \delta_{m,a}=\delta_{r,a}=M_a\sqrt{2x/n},\qquad
 \delta_{S,ab}=M_aM_b\sqrt{2x/n},\quad x=\log\frac{2K_{\mathrm{lag}}(2m+|E|)}\alpha.
\end{equation}
Intersect with $m_a\in[-1,1]$, $r_a\in[0,2]$, $S_{ab}\in[-1,1]$. Empty intersections are inconclusive. If $r_{a,+}$ is the covered upper endpoint, set $d_a=\min(1,2r_{a,+})$. Unit phase gives $S_{aa}\le d_a$. Padding the true $S$ to these diagonals preserves positivity, so minimizing $s$ subject to the block with those fixed diagonals and the covered $m,S_{ab}$ intervals gives $2s_*/t\le\sigma$ on coverage. A lower numerical certificate still requires dual or analytic validation. Unknown-noise bias in the squared raw statistic is not assumed removed.

For the five-cycle, let $d=\max_a d_a$ and $e=\max_{ab\in E}(|\widehat S_{ab}|+\delta_{S,ab})$. The dual $Q$ in~\eqref{eq:dual} yields $\one^\trans D\one\le5[\sqrt5d+(5-\sqrt5)e]$, and the generic PSD diagonal bound gives $\one^\trans D\one\le25d$. Put $\ell=\max(0,|\sum_a\widehat m_a|-\sum_a\delta_{m,a})$. The rank-one block certificate gives~\eqref{eq:finitecertificate} when $U>0$. This construction does not assert sharp physical realization for the finite-lag uncertainty optimizer.

For the saved exact-calibration illustration, the latent diagonal and mean are $p(t)$ and $m(t)$ from Appendix~\ref{app:exact}. With the same five edge events, set $e=2t(\max|\widehat h_{ab}|+R_h)$, where $R_h$ is the sampling radius only. The finite-lag value is
\begin{equation}
 \left(\frac{m(t)}t\right)^2
 \frac5{\sqrt5\,p(t)/(2t)+(5-\sqrt5)(\max|\widehat h_{ab}|+R_h)}.
\end{equation}
The preserved record uses seed $20261108$, $n=20{,}000$, one observed lag selected before sampling from a deterministic design grid, $\alpha=0.05$, and zero sensor-noise bounds. Its diffusion matrix is $(1-0.05)C_*+0.05I$. The inputs are $t=0.007351427907623247$, $m=0.007297516846907434$, $p\simeq0.0145412617745133$, $R_h=0.06403882306956016$, and $\max|\widehat h|+R_h=0.06924042714875084$. The values are $2.0504392460220857$ here and $2.009222468175152$ after derivative-bias inflation. They use the same base events, so no second confidence budget is spent. This floating illustration supplies exact $m,p$ and does not establish superiority when those quantities must also be estimated.

\section{Response under compensated gating}\label{app:overlap}
We record the response implication of the covariance construction in the anonymous Evidence Press candidate~\cite{evidencepress}. Its provenance relative to this project is unresolved. The following implication is derived here, not quoted as the source's response theorem.

Let $G$ be a finite backward generator with strictly positive off-diagonal entries and stationary law $\pi$. Put $\Pi=\one\pi$, choose $0<\kappa<\min_{i\ne j}G_{ij}/\pi_j$, and set $H=G+\kappa(I-\Pi)$. This is another generator with stationary law $\pi$. With $0<\varepsilon<1$ and $r=\kappa\varepsilon/(1-\varepsilon)$, add an idle state and define
\begin{equation}
 L_{\rm ext}=\begin{pmatrix}-r&r\pi\\\kappa\one&H-\kappa I\end{pmatrix}.
\end{equation}
Its stationary law is $(1-\varepsilon,\varepsilon\pi)$ and its entropy rate is $\varepsilon\sigma(H)$, since idle edges are reversible. On centered functions $Uf=(0,\varepsilon^{-1/2}f)^\trans$ is an isometry, and $L_{\rm ext}U=UG$. Since $\Pi$ is self-adjoint, $H_s=G_s+\kappa(I-\Pi)$; the active contribution of idle edges is $-\kappa I$. Hence $(L_{\rm ext})_sU=UG_s$ as well. The isometry and physical response identity imply $K_{\rm ext}(t)=K_G(t)$ and $R_{\rm ext}(t)=R_G(t)$ for every centered readout. The readout is zero when idle and large when active, violating unit support. No assertion about every target pair, authorship linkage or independent validation follows.

\end{document}